\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\U}{U_0}
\newcommand{\degc}{^\circ}
\newcommand{\ee}{e_{\triangle}}

\newcommand{\area}{\operatorname{area}}
\newcommand{\E}{\mathbb E}
\title{\textbf{Rhombus Exchanges, Pentagonal Turns and Lattice Rigidity in Extremal Matchstick Graphs}}
\author{Zixuan Ye}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let $\ee(n)$ be the maximum number of edges in a triangle-free matchstick graph of order $n$. We construct graphs with $2n-\sqrt{10n/7}-O(1)$ edges, disproving the conjectured upper bound $2n-\sqrt{2n}+O(1)$ of Geh\'er, Pach, Swanepoel and T\'oth. We prove $\ee(n)\le 2n-1-\gamma\sqrt n$ for $n\ge2$, where $\gamma\simeq0.870750$, determine the first eighteen values and solve the case of a single pentagonal defect. For graphs in a disk of radius $r>1$ we show that the loss in asymptotic edge density from $2$ has order $1/r$. Finally, every drawing attaining the unrestricted integer edge maximum lies in a single triangular lattice. The proofs use the order of projected edges, the transport of directions through rhombi, and the widths of triangular patches.
\end{abstract}
\tableofcontents{}

\section{Introduction}
A \emph{matchstick graph} in this paper is a finite simple graph with a specified straight-line drawing in the plane. Vertices are distinct, edges have length one, edges meet only at common endpoints, and no vertex is in the relative interior of an edge. Nonadjacent vertices can be closer than one. This freedom distinguishes the problems here from contact problems for equal disks. We count edges of the drawing, with no requirement that every pair at unit distance be joined.

\subsection{Three extremal questions}
Write $n,m$ for the numbers of vertices and edges and $\ee(n)$ for the maximum $m$ under the additional condition that the graph contains no triangle. Geh\'er, Pach, Swanepoel and T\'oth \cite[Problem 1 and Theorem 1]{GPST} proved
\[
 2n-\sqrt{2n}-O(1)\le\ee(n)\le 2n-\tfrac{\sqrt2}{5}\sqrt n.
\]
Their concluding remarks report an improvement of the coefficient on the right to $4\sqrt5/25$ by Winkler \cite{Winkler}, conjecture the upper bound $2n-\sqrt{2n}+O(1)$, and suggest the possible equality
\begin{equation}\label{old}
 \ee(n)=\floor{2n-\sqrt{2n-7/4}-3/2}.
\end{equation}
We refer throughout to version 2 of \cite{GPST}.

\begin{theorem}\label{main}
For $n\ge4$,
\[
 2n-2-\ceil{\sqrt{10n/7}+3/14}
 \ \le\ \ee(n)\ \le\ 2n-1-\gamma\sqrt n ,
\]
where
\[
 c=1-2/\pi,\quad A=5-6c/5,\quad
 J=A/4-1/8-c/(4\pi),\qquad \gamma=4\sqrt J/A .
\]
The upper bound holds also for $n=2,3$. Here $\gamma=0.87074998\ldots$. Formula \eqref{old} first fails at $n=12$, where $\ee(12)=18$.
\end{theorem}

The earlier lower bound in \cite[Proposition 3]{GPST} remains valid. Our lower bound disproves the asymptotic conjecture since $\sqrt{10/7}<\sqrt2$. One can even require every face boundary to be strictly convex along a sequence attaining the same second-order coefficient. The exact value of that coefficient for the unrestricted triangle-free problem remains open, including the existence of a limit.

Write $e_r(n)$ for the maximum without the triangle restriction when the drawing lies in a closed disk of radius $r$. In \cite[Problem 2, Theorem 2 and concluding remark 3]{GPST} the upper bound has the form $(2-c_2(r))n+O_r(1)$ with $c_2(r)=1/(20\cdot 3^{10r^2})$. The authors ask whether a loss of order $1/r$ holds.
\begin{theorem}\label{disk}
For fixed $r>1$ and $p=\floor{2r}$,
\[
 (2-1/p)n-O_r(1)\le e_r(n)\le(2-1/(3p-1))n+O_r(1).
\]
With bounded faces of length at most four, the maximum is $(2-1/p)n+O_r(1)$.
\end{theorem}
Thus both the lower and upper limits of $2-e_r(n)/n$ as $n\to\infty$ have order $1/r$ as $r\to\infty$. For example, for all sufficiently large $n$ depending on $r$, the additive term can be absorbed by halving $1/(3p-1)$. This answers the order question. It leaves a gap at fixed radius. We include the case of integral diameter, where the construction needs some care.

For unrestricted drawings Harborth's construction and the theorem of Lavoll\'ee and Swanepoel \cite{Harborth,LS} give the exact maximum
\[
 E(n)=3n-\ceil{\sqrt{12n-3}} .
\]
We study the drawings attaining that integer, including orders where rounding permits slack in the real inequality. A unit triangular lattice is a translate of $\Z u+\Z v$ for unit vectors $u,v$ meeting at $60\degc$.
\begin{theorem}\label{rigid}
Every drawing with $E(n)$ edges is contained in a single unit triangular lattice (up to an isometry). All unit pairs are joined. For $n\ge3$ the graph is 2-connected and all bounded faces are equilateral triangles.
\end{theorem}

\subsection{Plan of the proofs}
Unit quadrilaterals transmit both edge directions exactly. Our construction turns two moving directions around at a pentagon, so that each of them can pass the same background directions again. The upper bounds account for the width occupied by the directions still in use. This refines the rhombus-chain count of \cite{GPST,GT}, related to the study of parallelogram tilings \cite{KS,Kenyon}. With one pentagon we can collapse entire chains and bound the remaining interactions sharply.

At the unrestricted edge maximum the rigid pieces are patches of triangles. We use the lattice-component approach of \cite{LS}. The crucial extra restriction for the integer equality case is that a single patch can supply at most $k-3$ sides of a $k$-sided nontriangular face. It bounds both the main patch and the area that can be left for smaller patches. All finite checks for this paper are included below.

\subsection{Conventions and area bounds}
Count face lengths with multiplicities over all boundary walks. A bridge has two sides. A bounded face has a cycle on its boundary. A simple equilateral quadrilateral is a rhombus, as follows by intersecting the unit circles about opposite vertices. We use the classical polygonal isoperimetric inequality for at most $b$ corners and perimeter $L$,
\[
 \area\le L^2\cot(\pi/b)/(4b)\qquad(b\ge3).
\]
For a possibly self-intersecting closed walk of $b$ unit steps the signed area has the same upper bound with $L=b$. Indeed write its complex vertices as $z_j=\sum_{l=0}^{b-1}c_l\exp(2\pi ilj/b)$. Orthogonality gives signed area $(b/2)\sum_l|c_l|^2\sin(2\pi l/b)$ and sum of squared edge lengths $4b\sum_l |c_l|^2\sin^2(\pi l/b)=b$. The ratio on each nonconstant mode is $\cot(\pi l/b)/4$. Its maximum occurs at $l=1$. This proves the convex polygon bound as well. Among convex polygons with at most $b$ vertices and perimeter at most $L$, a maximizer exists by compactness after fixing one vertex (allow repetitions or collinearities and suppress them). It has positive area and perimeter $L$. If two successive sides between three extreme vertices are unequal, moving the middle vertex slightly along the ellipse of fixed distance sum to its neighbours can increase its height over their chord, preserving strict convexity. Indeed the only maximum on that half ellipse is on the perpendicular bisector. Thus all sides are equal. Scale the walk bound to this side length, using that $\cot(\pi/h)/h$ increases with $h\ge3$ by differentiation. This also bounds the area of a simple polygon by passing to its convex hull, whose perimeter cannot increase by the triangle inequality. We also use the lower bound $\U=\sqrt3/4$ for the area of a simple unit pentagon \cite[Theorem 1 and its odd-polygon consequence]{BKM}.

\section{A construction with repeated changes of direction}\label{construction}
\subsection{A twelve-vertex example}
Put $O=(0,0)$, $H=(1,0)$,
\[
 A_0=(3\sqrt{11}/10,1/10),\qquad B_0=(\sqrt{21}/5,2/5).
\]
In the hexagon $O,H,H+A_0,H+A_0+B_0,A_0+B_0,B_0$ join the interior point $A_0$ to $O,H+A_0,A_0+B_0$. The three unit vectors in increasing angular order give a convex hexagon divided into three rhombi. Reflect the patch in $y=1/2$ and join $O$ to its image. The two patches intersect in precisely the edge from $A_0+B_0$ to $H+A_0+B_0$. The added vertical edge lies on their left. Each patch is bipartite, the common edge permits consistent bipartite colours, and the endpoints of the new edge have no common neighbour. We obtain $2\cdot7-2=12$ vertices and $2\cdot9-1+1=18$ edges. The right side of \eqref{old} is 17.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=3.25,line join=round]
\pgfmathsetmacro{\ax}{3*sqrt(11)/10}
\pgfmathsetmacro{\bx}{sqrt(21)/5}
\pgfmathsetmacro{\sx}{\ax+\bx}
\fill[orange!25] (0,0)--(\bx,.4)--(\sx,.5)--(\bx,.6)--(0,1)--cycle;
\foreach \y/\s in {0/1,1/-1}{
\begin{scope}[shift={(0,\y)},yscale=\s]
\draw[fill=teal!10] (0,0)--(1,0)--({1+\ax},.1)--({1+\sx},.5)--(\sx,.5)--(\bx,.4)--cycle;
\draw (0,0)--(\ax,.1)--({1+\ax},.1) (\ax,.1)--(\sx,.5);
\foreach \x/\h in {0/0,1/0,\ax/.1,{1+\ax}/.1,{1+\sx}/.5,\sx/.5,\bx/.4}
 \fill (\x,\h) circle (.018);
\end{scope}}
\draw (0,0)--(0,1);
\node[left] at (0,0) {$O$}; \node[left] at (0,1) {$O'$};
\node[below] at (1,0) {$H$}; \node[above left] at (\ax,.1) {$A_0$};
\node[above left] at (\bx,.4) {$B_0$};
\end{tikzpicture}
\caption{The first failure of \eqref{old}. The pentagon joins two patches that share a horizontal edge.}
\end{figure}

\subsection{The two moves}
Use a path of $q\ge2$ rightward unit steps as the active upper boundary. Order steps by angle from the horizontal. If consecutive angles increase, interchange the steps by attaching a rhombus above the path. This adds one vertex and two edges. Sorting into decreasing order takes one exchange for every initially increasing pair, since an adjacent exchange changes just one comparison.

For a \emph{left turn}, replace the first two steps, of sum $S$, by a nearly vertical upward unit step $W$ followed by two downward-sloping rightward steps of sum $S-W$. Leave $W$ on the left boundary and keep the other two steps active. For a \emph{right turn}, replace the last two steps of sum $S$ by two upward-sloping rightward steps of sum $S+W$ followed by $-W$. Leave the last step on the right boundary. In both cases an old two-edge path is supplemented by a new three-edge path. This adds two vertices and three edges.

\begin{proposition}\label{family}
For every $q\ge2$, $h\ge0$ and $d=q+h$ there is a triangle-free drawing with a strictly convex outer boundary, $h$ bounded pentagons and all other bounded faces rhombi, with
\begin{equation}\label{count}
 n=1+\frac{d(d+1)}2+(d-2)h-\floor{5h^2/4},
 \qquad m=2n-d-2.
\end{equation}
\end{proposition}
\begin{proof}
Use $A_0,B_0$ and $q-2$ distinct rightward unit vectors with vertical components in $(-0.08,0.08)$, called background steps. Begin in increasing order. Sort completely. The positive pair is now at the left. Perform $h$ turns, odd ones on the left and even ones on the right. Put
\[
 S_0=A_0+B_0,\qquad W_i=((-1)^i i\eps,\sqrt{1-i^2\eps^2}),
 \qquad S_i=S_{i-1}+(-1)^i W_i.
\]
At turn $i$ the new active pair has sum $S_i$. For $S=(x,y)$ with $0<|S|<2$ the corresponding two unit vectors are
\[
 S/2\ \pm\ \sqrt{|S|^{-2}-1/4}\,(-y,x).
\]
At $\eps=0$ the pairs alternate between the reflections of $A_0,B_0$ in the horizontal axis and $A_0,B_0$ themselves. The pentagon at the left is simple and positively oriented when traversed along the old steps and back along the new path. Its two sloping paths meet only at the right endpoint, one climbing and one descending towards it. The analogous paths on the right separate from their common left endpoint. These properties hold in either internal order of each pair. For fixed $h$, continuity therefore gives a sufficiently small $\eps>0$ preserving simplicity, orientation, rightward slopes and strict separation of each pair from all background angles.

Place each new pair in increasing order and sort the active path completely. Each of the two steps passes every background step, and the two exchange once with each other. This gives $2(q-2)+1=2q-3$ exchanges per turn and brings the pair to the end needed for the next turn. Finally sort the left side going upwards and the right side going downwards. Indeed the odd $W_i$ have increasing angles in chronological order and the even ones decreasing angles. Thus on the right the reversed, negated list has increasing angles. In both cases interpret angles relative to the traversal direction. The added rhombi lie to the left of the traversed path.

We justify global injectivity. During the first sort each exchange raises the path strictly inside its affected interval. The final path lies strictly above the initial path except at their common endpoints, by strict slope order and the chord between the endpoints. Thus the rhombi fill a disk, with new vertices strictly above the old path. Thereafter perform the gluings first on an abstract disk. Each gluing is along a proper boundary arc of two edges, with fresh remaining vertices. It preserves the disk. Every face maps to a simple positively oriented polygon.

Around the resulting boundary, the initial path, right side upwards, final active path backwards and left side downwards have strictly increasing directions within each list. The nearly vertical sides and nearly horizontal paths give positive jumps less than $\pi$ at the joins and a total turn of $2\pi$. For $h=1$ the missing right side gives a direct join from a positive slope to a reversed negative slope, again with turn in $(0,\pi)$. The case $h=0$ is the initial sort. This boundary is strictly convex. Indeed relative to each directed side the signed height of successive vertices first increases and then decreases back to zero, staying positive at all nonincident vertices.

Map each abstract face homeomorphically to its polygon, linearly on the edges. Off the image of the edges, face winding numbers sum to the boundary winding number by cancellation. Thus multiplicity is one inside and zero outside. Every neighbourhood of an interior point covers a neighbourhood of its image. At a vertex this follows because the incident positive angles concatenate to a positive multiple of $2\pi$, and on an interior edge the two faces occupy opposite sides. Consequently no interior point can map to the boundary or have the same image as another interior point. The boundary itself is injective. This proves the embedding assertion including absence of vertex-edge contacts.

The initial path is triangle-free. A pentagon adds a path with two fresh internal vertices. A rhombus adds a vertex with neighbours at distance greater than one, since the directions exchanged differ by less than $\pi/2$. Neither operation creates a triangle. There are $\binom q2$ initial exchanges and
$\binom{\ceil{h/2}}2+\binom{\floor{h/2}}2=\floor{h/2}\floor{(h-1)/2}$ side exchanges. Hence
\[
 n=1+q(q+1)/2+(2q-1)h+\floor{h/2}\floor{(h-1)/2}.
\]
The quantity $2n-m$ starts at $q+2$ and increases by one exactly at the turns. Substitution gives \eqref{count}.
\end{proof}

For an integer $d\ge2$ take $h$ nearest to $2(d-2)/5$. Then $0\le h\le d-2$, and completing the square in \eqref{count} gives
\[
 n\ge 7d^2/10-3d/10+9/5-5/16 .
\]
For a prescribed order $N\ge4$, set $d=\ceil{\sqrt{10N/7}+3/14}$. The last display is at least $N$. Delete surplus vertices in reverse order of creation, deleting the internal vertices of a new three-edge path successively, then peeling the original path if necessary. Each deletion costs at most two edges, proving the lower bound of Theorem~\ref{main}.

\subsection{Making all faces strictly convex}
A turn in the preceding proof can have reflex corners. We record a variant showing that they are unnecessary for the asymptotic improvement. Let $a,b$ stand for $A_0,B_0$ and $a',b'$ for their horizontal-axis reflections. Use $q-4$ background steps, written $X$ in decreasing order, and four additional steps. The following lists give limiting directions. The arrows alternate between attaching a pentagon and moving the indicated pair across a block.
\[
 a\,b\,a\,X\,a'
 \longrightarrow a'\,b'\,a\,X\,a'
 \longrightarrow a\,X\,a'\,b'\,a'
 \longrightarrow a\,X\,a'\,b\,a
 \longrightarrow a\,b\,a\,X\,a'.
\]
At either end the old pair is increasing and the new pair decreasing. In the second arrow move the first two steps past $aX$, and in the fourth move the last two past $Xa^{\prime}$. With vertical side, the five successive turns of each pentagon are strictly between $0$ and $\pi$ by these orders and the signs of the slopes. Each move across the intervening block uses $2(q-3)$ increasing exchanges.

Take $q\ge4$. Start with all steps in increasing order, perturbing the two copies of $a$ to be distinct. Reach the first displayed list by adjacent exchanges of pairs whose initial and target orders differ. This uses $\binom q2-O(1)$ exchanges because the two positive copies and $b$ precede the entire descending background in the target, and $a'$ comes last. The initial path is the lower boundary of the Minkowski sum of the $q$ step segments $[0,v]$. Indeed, to minimize height at fixed horizontal displacement with coefficients in $[0,1]$, fill steps in order of increasing slope. Any use of a steeper step while a less steep one has capacity permits a strictly improving transfer of horizontal displacement. Hence at each interior abscissa the minimizing coefficients are unique and consist of an initial block of ones, at most one fractional entry and zeros. In particular the first step $a'$ must be used, and if it is only partially used no other step can occur. On the target path $a'$ is last. The two paths therefore meet only at their endpoints. This proves that the initial exchanges again fill a disk.

For any finite number $h\ge2$ of turns, choose the horizontal components of the $W_i$ in small independent open intervals preserving both side orders. At each turn use the \emph{actual} input sum $S$ and split $S\pm W_i$ as above. Continuity preserves every required strict inequality, since the block moves never exchange two copies of the same limiting direction. To avoid a new step equal to a retained step $v$, exclude $|S\pm W_i-v|=1$. Since $|S|>1$, the centre $S-v$ is nonzero, so this excludes at most two choices on the unit circle. Thus all active directions can be kept distinct. Finish by sorting the top and both sides. The disk argument applies since both side lists are nonempty and the final top path is again in strictly decreasing order. Every new adjacent exchange still has angular difference less than $\pi/2$. The turns and block moves add $2h+2(q-3)h$ vertices, the side sorts add $h^2/4+O(h)$, and the final top sort adds at most $4q$ since the background is still decreasing. For $q=3s,h=2s$, $s\to\infty$, we obtain
\[
 n=q^2/2+2qh+h^2/4+O(d)=7d^2/10+O(d),\qquad m=2n-d-2 .
\]

\section{Sweeping rhombi}\label{sweep}
\subsection{Chains, order and width}
Join opposite edges through each bounded rhombus face. The equivalence classes generated on the edges are called \emph{chains}. We allow a single edge on no rhombus to be a chain. For clarity, chains in this section are sequences of parallel edges, not paths of the construction. Each edge has at most two neighbours in its chain. Connecting successive midpoints advances strictly along one choice of the normal to the carried edges, since consecutive rhombi lie on opposite sides of the common edge. Hence there are no cyclic chains. In what follows a crossing of two chains means a common rhombus.

\begin{lemma}[Sweep]\label{sweeping}
Two chains cross at most once. For any generic horizontal axis there is an ordered sequence of exchanges in which each nonsingleton chain is active for one interval of events. At an event the active edges have disjoint open horizontal projections, and the two exchanging chains are consecutive in horizontal order.
\end{lemma}
\begin{proof}
Avoid vertical edges and coincident horizontal coordinates of distinct vertices. Compare faces to be swept, here just the bounded rhombi, when their open horizontal projections overlap. Order the lower one first. Vertical sections are intervals, so their order cannot change on the common open projection. A directed triangle is impossible because three pairwise overlapping open intervals have a common point. In a shortest longer directed cycle, the two neighbours of the interval with smallest right endpoint overlap just to the left of that endpoint. Either direction of this chord shortens the cycle. Use a topological ordering.

Between events keep precisely the edges whose lower face is a processed rhombus and whose upper face is an unprocessed rhombus. If two have overlapping open projections, a generic vertical line there puts the upper face of the lower edge before, or equal to, the lower face of the upper edge, a contradiction. For the current rhombus insert any missing lower edges. No other retained edge can project into its open projection. On a shared generic vertical line an edge below would have an unprocessed upper face preceding the current face, unless the edge is a lower input itself. Above, the argument reverses.

Replace the two inputs by the two upper edges and remove outputs having no next rhombus. Carry labels across opposite edges. The label of a chain runs without interruption because consecutive events on it share an edge and are ordered from below. The rightward slopes on the lower path are increasing and on the upper path decreasing. Two labels once exchanged cannot exchange again, since their relative order cannot otherwise change. This proves the chain property used in \cite{GPST,GT} together with the asserted simultaneous projection bound.
\end{proof}

Write $\sigma(u,v)=|\det(u,v)|$ for unit representatives of two unoriented directions. In a crossing the advance of the $u$-chain along its normal is $\sigma(u,v)$, the area of the rhombus. Let $K$ be the number of chains and $Q$ the number of rhombi. In a connected drawing with a cycle, denote outer length by $b$ and the number of bounded $i$-faces by $f_i$. For triangle-free graphs put
\[
 d=2n-m-2,\qquad f=\sum_{i\ge5} f_i,\qquad H=\sum_{i\ge5}(i-4)f_i .
\]
Euler's formula, incidence counting, and counting chain ends give
\begin{equation}\label{Euler}
 b+H=2d,\qquad n=Q+d+1-f,\qquad
 K=\tfrac12\left(b+\sum_{i\ge5}i f_i\right)=d+2f .
\end{equation}
In particular $Q\le\binom K2$. For a fixed chain $C$ of direction $u$, its total advance is at most the width normal to $u$, which is at most half the variation of the outer walk in this direction. Subtracting from half the variation over \emph{all} chain ends gives
\begin{equation}\label{width}
 \sum_{C'\ne C,\ C'\text{ misses }C} \sigma(u,u_{C'})
 \ \ge\ \tfrac12\sum_{F:\,|F|\ge5}\ \sum_{e\in\partial F}\sigma(u,u_e),
\end{equation}
where the faces on the right are bounded. This is strict if $C$ starts on a simple long face. That face extends behind the initial edge, whereas the chain moves outwards. For a singleton the advance is zero and strictness follows from positive width. We use the simple fact that the whole graph is inside the convex hull of the outer walk.

\subsection{A weighted exchange inequality}
For a connected drawing and a fixed axis let $x_e$ be the absolute horizontal component of a unit edge. Put
\[
 B=\tfrac12\sum_{e\in\partial F_\infty} x_e,\qquad
 D=\tfrac12\sum_{F\ \mathrm{bounded},\ |F|\ne4}\ \sum_{e\in\partial F}x_e .
\]
Here and below an edge can be counted twice in a face boundary.
\begin{lemma}\label{weight}
With $u_F,v_F$ the two side directions of a rhombus,
\[
 \sum_{F\ \mathrm{rhombus}}x_{u_F}x_{v_F}\le B^2/2+BD.
\]
\end{lemma}
\begin{proof}
We weight the increasing-pair count of \cite[Definition 1]{GPST} and allow gaps between projected edges. For the active list use the sum of $x_e x_{e'}$ over left-to-right pairs with strictly increasing slopes. A swap removes its own product and leaves all other pair contributions unchanged. Deletion never increases the sum. Inserting weight $z$ after cumulative inserted weight $a$ contributes at most
\[
 z\min(B,a)\le\int_a^{a+z}\min(B,t)\,dt ,
\]
since the horizontal span is at most $B$. At most one edge per chain is inserted, so the total inserted weight is at most $B+D$ by counting ends. The initial and final lists are empty. Summation proves the result for generic axes, and continuity removes this restriction.
\end{proof}

\begin{lemma}\label{odd}
If $k$ is odd and $k$ unit vectors $(a_i,b_i)$ sum to zero, then $\sum b_i^2\ge1+1/k$.
\end{lemma}
\begin{proof}
Put $t=|a_1|=\min_i|a_i|$ after relabelling. The sum of the $k$ signs of $a_i$, choosing either sign at a zero, has absolute value at least one. Since $\sum a_i=0$, we have $\sum(1-|a_i|)\ge1$. The terms after the first sum to at least $t$, giving
\[
 \sum b_i^2\ge1-t^2+(1+t)t=1+t.
\]
Also $\sum_{i>1} b_i=-b_1$ gives $\sum b_i^2\ge k(1-t^2)/(k-1)$. Use the first bound when $t\ge1/k$ and the second otherwise.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
Take the axis uniformly modulo $\pi$. For $s=\sigma(u,v)$, direct integration of the product of absolute cosines yields
\[
 2\E(x_u x_v)=g(s)=\frac2\pi(s+\sqrt{1-s^2}\arccos s),
 \qquad 1-cs\le g(s)\le1-cs^2.
\]
Indeed for an angle $\alpha\in[0,\pi/2]$ split the integral on $[-\pi/2,\pi/2]$ at $\alpha-\pi/2$ and use $s=\sin\alpha$. With $s=\cos y$, the derivatives with respect to $s$ and $s^2$ are $-2y\cot y/\pi$ and $-y/(\pi\sin y)$, respectively. The former decreases and the latter increases as $s$ increases. The chord bounds follow.

It suffices to take a connected extremizer. Separated components could be placed successively side by side and joined by unit bridges between extreme points. Trees satisfy the result directly. Multiply Lemma~\ref{weight} by two and average. The left side is at least $Q-c b^2/(4\pi)$ by the area bound. On the right $\E B^2\le b^2/8$. For each outer edge and an odd bounded face of length $i$, Lemma~\ref{odd} applied along the outer edge gives a sum of $g$ over the facial edges at most $i-c(1+1/i)$. This applies to walks as well. For $i\ge6$, $i\le3(i-4)$, and the bound at five is $A$. Hence
\[
 Q\le (1/8+c/(4\pi))b^2+(A/4)bH
    =(A/2)bd-Jb^2\le \frac{A^2}{16J}d^2 .
\]
Here $J>0$ and $C=A^2/(16J)>1$, directly from $3.14<\pi<22/7$. By \eqref{Euler}, $n\le Cd^2+d+1\le C(d+1)^2$. This is the desired bound.
\end{proof}

\section{One pentagon and the first eighteen orders}
\subsection{Contraction without an embedding hypothesis}
\begin{theorem}\label{onepent}
Among connected triangle-free drawings with precisely one bounded pentagon and all other bounded faces quadrilateral, the maximum order at fixed $d=2n-m-2$ is
\[
 \frac{d^2+3d-4}{2}\qquad (d\ge3).
\]
\end{theorem}
\begin{proof}
Call the pentagon $P$. It is simple, as any repeated vertex would give a closed subwalk of length at most two and leave at most three steps. No chain joins two sides of $P$. Indeed such sides would have opposite orientations around $P$, because the chain exits across one and reaches the other from outside. They cannot be consecutive. After cyclic relabelling the positively oriented pentagon has vectors $u,w,-u,z,t$. The midpoint displacement from the first to the third edge is $w$, with $\det(u,w)<0$. Its boundary as an oriented sum is the parallelogram on $u,w$ and the equilateral triangle on $w,z,t$ based at the same initial vertex. The first has negative orientation. Nonnegative winding of $P$ forces the entire parallelogram to lie in that triangle. Only vertex pairs of the unit equilateral triangle have distance one, a contradiction.

Thus five special chains run from $P$ to the exterior. The other $k=d-3$ chains have both ends on the exterior. Contract any collection of these ordinary chains by setting their carried edge vectors to zero. Each rhombus still closes because opposite sides are modified together, and $P$ is unchanged. The vectors integrate to vertex positions because every simple cycle is, up to sign, the sum of the oriented faces in its interior. The new positions may coincide. Each surviving positive-area face is translated, and each collapsed rhombus has winding zero off its image. By cancellation the sum of surviving areas equals the signed outer area and all surviving faces lie in the convex hull of the outer walk. The width argument still applies to a retained chain, since collapsed steps have zero displacement and its positive steps belong to surviving faces.

Contract all ordinary chains. The outer walk now has five unit steps, one in each direction of $P$ with multiplicities. For any special chain the advance is strictly less than half the sum of the five absolute normal projections. No one projection exceeds half the sum, by closure of $P$. Thus each chain misses at least two of the other four. The crossing graph on the five chains has maximum degree two.

Five crossings would force a five-cycle. Join the unoriented directions in cyclic graph order by shortest arcs of lengths $\alpha_i$ on the circle of circumference $\pi$. Their total length is at least $\pi$. Otherwise lifting this closed path to the line gives zero net displacement and range less than $\pi/2$. The absolute projections on the mid-direction of the range would all exceed $1/\sqrt2$. At least three have the same sign and the other two cannot cancel them. Therefore the rhombi alone have area
$\sum\sin\alpha_i\ge(2/\pi)\sum\alpha_i\ge2$,
exceeding $5\cot(\pi/5)/4$. There are at most four special crossings.

Retain next one ordinary chain together with the five special chains. If it crossed all five, its advance would equal the full sum of the absolute normal projections of the pentagon. The two additional outer steps contribute zero in this projection, so the width bound is half that positive sum. Thus each ordinary chain crosses at most four special chains. We obtain
\[
 Q\le4+4k+\binom k2,\qquad n=Q+d\le (d^2+3d-4)/2.
\]
Proposition~\ref{family} with $q=d-1,h=1$ attains equality.
\end{proof}

\subsection{Angular intervals and path decompositions}\label{forest}
Partition directions modulo $\pi$ into $q\ge2$ equal intervals. For a drawing of Euclidean diameter $L$ choose an integer $p\ge1$ with
$(p+1)\cos(\pi/(2q))>L$.
Let $K_i$ be the number of chain directions in interval $i$, counting chains separately. Sweep \emph{all} rhombi with the mid-axis of this interval as horizontal, perturbing slightly if necessary. At most $p$ labels of that interval coexist, by disjoint projection. Recording these labels at every exchange after insertion and before deletion gives a path decomposition of the induced crossing graph of width at most $p-1$. Indeed each label is present on an interval of events and endpoints of every crossing appear together. Singletons can have individual bags. In exit order each chain has at most $p-1$ later neighbours, with simultaneous exits ordered arbitrarily. Thus the number of within-interval crossings is at most
\[
 \sum_i F_p(K_i)\le F_p(K),\qquad
 F_p(k)=\sum_{j=0}^{k-1}\min(j,p-1).
\]
The inequality follows from nondecreasing increments. For $p=2$ the graph in each interval is a forest.

Under uniform rotation of the partition a rhombus of acute angle $\alpha$ is split with probability $\min(1,q\alpha/\pi)\le\sin\alpha/\sin(\pi/q)$ by concavity and monotonicity on $[0,\pi/2]$. With $S$ the area of all rhombi we conclude
\begin{equation}\label{group}
 Q\le F_p(K)+\floor{S/\sin(\pi/q)} .
\end{equation}

\begin{proposition}\label{small}
For $n=1,\ldots,18$ the values of $\ee(n)$ in order are
\[
 0,\ 1,\ 2,\ 4,\ 5,\ 7,\ 9,\ 10,\ 12,\ 14,\ 16,\ 18,\ 19,\ 21,\ 23,\ 25,\ 27,\ 29 .
\]
\end{proposition}
\begin{proof}
We may again take a connected maximizer by joining components. Consider a connected graph containing a cycle, so $b\ge4$. If $f=0$, \eqref{Euler} gives $n\le1+d+\binom d2$. If $b=4$, there is no distinct unit rhombus inside the outer rhombus. In the basis of its sides the latter is a unit square. Each inner side vector has coordinate one-norm at least one by the triangle inequality, but the sum of the one-norms of two consecutive sides is at most two by the box widths. Equality forces each vector along a basis direction, giving the outer rhombus itself. Thus if $f>0$ and $b=4$ then $Q=0$.

It follows that $d\le2$ gives $n\le4$, and $d\le3$ gives $n\le7$ using Theorem~\ref{onepent} for $b=5,H=1$. For $d=4$ it remains to show $n\le12$. The cases $f=0$, $b=4$ and $b=7$ have been handled. When $b=5$ the diameter is at most two because the outer walk spans the convex hull and any two of its vertices are joined along it in at most two steps. Take $p=q=2$ in \eqref{group}. The outer area is less than two, so $Q\le K$, giving $n\le9+f\le12$.

Let $b=6$. Now $H=2$, so $f=1$ or $2$. If the diameter $L>2$, a pair realizing it on the outer walk splits the walk into two three-step paths. Put the chord on $[0,L]$ and write $(x_1,y_1),(x_2,y_2)$ for the intermediate points on either path from left to right. The two end steps have horizontal components summing to at least $L-1$, since the middle step contributes at most one. Thus $y_1^2+y_2^2\le2(3-L)$ by $1-x^2\le2(1-x)$. The unsigned magnitude of the area closed by the chord is
\[
 |x_2y_1+(L-x_1)y_2|/2\le |y_1|+|y_2|\le2\sqrt{3-L}.
\]
Consequently $L<3$ and the outer area is at most $4\sqrt{3-L}$ in this case. Choose the least $q\ge2$ with $3\cos(\pi/(2q))>L$. For $q\le4$ the area bound $S\le3\sqrt3/2$ gives $S/\sin(\pi/q)<4$. For $q\ge5$ minimality implies $L\ge3\cos(\pi/(2(q-1)))>2$ and
\[
 qS\le \pi\sqrt6\,q/(q-1)\le 5\pi\sqrt6/4 <8\sqrt2\le 4q\sin(\pi/q).
\]
Thus \eqref{group} with $p=2$ gives $Q\le K+2$, enough for $f=1$.

When $f=2$ both long faces are simple pentagons, so subtract $\sqrt3/2$ from either outer area bound. For $q\le4$ this gives $S/\sin(\pi/q)\le\sqrt6<3$. For $q\ge5$,
\[
 qS\le 5\pi\sqrt6/4-5\sqrt3/2 <6\le 3q\sin(\pi/q).
\]
Now $Q\le K+1=9$, hence $n\le12$. This finishes the upper bounds by $m=2n-d-2$, with trees checked directly. For the lower bounds use \eqref{count} at $(q,h)=(2,0),(3,0),(3,1),(4,1)$, of orders $4,7,12,18$, and the reverse deletions above. For $n\le3$ use paths. Direct substitution proves the last assertion of Theorem~\ref{main}.
\end{proof}

\section{Density in a disk}
\subsection{Replacing longer paths}
The sweep also works if some faces have more than two inputs. This gives a criterion for the sharp coefficient $1/p$ that allows linearly many long faces. Throughout this section let $r,p$ be as in Theorem~\ref{disk}, and choose
\[
 \max\{2r/(p+1),(p-1)/p\}<\rho<1.
\]
Partition the unoriented directions into $q$ equal intervals with $\cos(\pi/(2q))>\rho$. In each interval use its bisector as horizontal. Select every simple bounded face all of whose sides belong to this interval and whose interior intersects every vertical line in an interval or the empty set. Its boundary consists of two rightward paths from its left to its right extreme. Each path has at most $p$ edges. If the longer one has $k$ edges, its horizontal displacement exceeds $k-1$, so both paths have $k$ edges.

\begin{lemma}\label{block}
If $R$ bounded faces are not selected and there are $c_0$ connected components, then
\[
 m\le (2-1/p)(n-c_0+R).
\]
\end{lemma}
\begin{proof}
Sweep the selected faces in each interval separately as in Lemma~\ref{sweeping}. The ordering argument uses only the connected vertical sections and disjoint interiors. The input and output blocks each cover the projection of the face, so the same list construction applies. At most $p$ edges coexist. Count strictly increasing pairs of slopes in the list, in their left-to-right order. An insertion adds at most $p-1$, deletion never increases the count, and a rhombus decreases it by one.

For a block of size $k\ge3$, the change in pairs involving any one outside edge is at most $k-2$. To see this, take the lower path vectors and the negatives of the upper path vectors. They sum to zero. Each open side of a line through zero avoiding the $2k$ endpoints contains at least two. Indeed all vectors cannot be on one side, and $2k-1$ vectors in an open semicircle have sum of length greater than one. Remove the two extreme vectors in angular order. Their sum has strictly positive dot product with every remaining vector, so removal strictly decreases the norm. Iterate down to one vector. Compare also the semicircle argument in \cite[Lemma 2]{Stewart}. At any slope threshold the two half-plane counts are $k$ plus and minus the difference in the numbers above threshold on the paths. Perturbing the threshold handles ties for either strict comparison.

The internal increase is at most $(k-1)(k-2)-1$. For $k\ge5$ this follows from $\binom{k}{2}$. For $k=4$ a gain of six would require a nonincreasing lower path and a strictly increasing upper one, impossible because the lower path starts strictly less steeply and ends strictly more steeply than the upper one.

For $k=3$, a strictly increasing upper path would place both extreme vertical components of the lower triple strictly outside the range of the upper triple, one on each side. The sums of components agree. Consequently the sum of $\sqrt{1-y^2}$ over the lower triple would be strictly smaller, contradicting equal horizontal displacements. Indeed for triples with equal sum the wider triple has larger or equal sums of the largest one and two entries. Its sum of $(y-s)_+=\max(y-s,0)$ is therefore at least as large for every $s$ (maximize over the number of entries taken), strictly so on an interval. Integrating against the negative second derivative of $\sqrt{1-s^2}$ over a compact subinterval of $(-1,1)$ containing all entries proves the comparison by two integrations, since affine terms cancel. A nonincreasing lower path would likewise force the upper triple to be wider. Thus there is at least one increasing pair below and at most two above.

In total the change is at most $(p-1)(k-2)-1$, including $k=2$. Let $N_k$ count the selected faces of length $2k$ and $N=\sum N_k$. At most $m-\sum kN_k$ edges are inserted from outside, since each output edge is produced once, and the direction intervals use disjoint edges. Starting and ending with empty lists gives
\[
 0\le(p-1)(m-2N)-N .
\]
Substitute $N=m-n+c_0-R$ by Euler's formula.
\end{proof}

\subsection{Bounding the exceptions}
First remove vertices of degree at most one successively. Each costs at most one edge, so an upper bound of slope at least one passes back to the original graph. In the remaining nonempty graph all bounded faces of length three through five are simple. Indeed a repeated vertex would split a walk into closed walks, each of length at least three since immediate reversals require a leaf. Separate boundary walks also cost at least three each. Triangles and pentagons together number at most $\pi r^2/\U$. By the random rotation in Section~\ref{forest}, some partition splits at most $\pi r^2/\sin(\pi/q)$ rhombi. Every unsplit rhombus is selected. Writing $f_k$ for bounded face counts and $b$ for the length of the outer face, we have
\[
 \Delta=2n-m=2c_0+b/2-f_3/2+\sum_{k\ge5}(k-4)f_k/2 .
\]
Hence $R\le\Delta+O_r(1)$. Lemma~\ref{block} gives $n\le(3p-1)\Delta+O_r(1)$ as required. If originally all bounded faces have length at most four, we may work directly without pruning. Ignoring isolated points, the only possible boundaries are triangles and simple quadrilaterals, since a spur would add two steps to a cycle. Isolated points do not affect the sweep or the number of faces. Thus $R=O_r(1)$ and the stronger bound follows.

\subsection{Rows at integral diameter}
Use $N$ horizontal rows of $p$ consecutive points spaced one apart. Join neighbours on each row and corresponding points on consecutive rows. Translate successive rows by unit steps with positive vertical component and alternating horizontal sign. The strips have disjoint interiors and all bounded faces are rhombi. For $p<2r$, equal sufficiently small vertical increments work, since for fixed $N$ the limiting segment of length $p$ fits with room to spare.

For $p=2r$ we have $p\ge3$. Put $t_i=\eps\,16^{-i}$, $0<\eps\le1/16$, and starting from $x_N=y_N=0$ define backwards
\[
 x_i=\frac{2t_i^2}{1+t_i^2}-x_{i+1},\qquad
 y_i=\frac{2t_i}{1+t_i^2}+y_{i+1}.
\]
Row $i$ at height $-y_i$ starts at $x_i$ for even $i$ and $1-x_i$ for odd $i$, $0\le i<N$. The translation has component magnitudes $(1-t_i^2)/(1+t_i^2)$ and $2t_i/(1+t_i^2)$. The alternating sum and the geometric series give
\[
 (512/257-2/256)t_i^2\le x_i\le2t_i^2,\qquad y_i\le32t_i/15 .
\]
Thus $x_i^2+y_i^2\le(4/256+1024/225)t_i^2<3x_i\le px_i$. The farther endpoint of either type of row is in the disk centred at $(p/2,0)$ of radius $p/2$. Now $n=pN$ and $m=2pN-p-N$. For any remainder use a prefix of an additional row, planning for that row from the outset. This finishes Theorem~\ref{disk}.

\section{Rigidity at the integer edge maximum}
\subsection{Reductions}
Put $\phi(n)=\sqrt{12n-3}$. We use the exact edge theorem \cite{Harborth,LS} as stated in the introduction. A maximizer is connected, since otherwise we can place components side by side and join successive extreme vertices by horizontal unit edges. Orders through three are immediate. For $n\ge4$, $\phi(n)-\phi(n-1)<1$, hence $E(n)-E(n-1)\ge2$ and the minimum degree is at least two. A cut vertex would split the graph into two parts meeting only at that vertex, of orders $i,j\ge3$ with $i+j=n+1$. For $n\ge6$, concavity gives
\[
 \phi(i)+\phi(j)\ge\phi(3)+\phi(n-2)>\phi(n)+4
\]
by checking $n=6$ and using decreasing increments. This would give fewer than $3n-\phi(n)-1$ edges. At $n=5$ the two parts have at most six edges together, whereas $E(5)=7$. All face boundaries are therefore simple cycles.

No bounded face of length $k\ge4$ can have all vertices in any one unit triangular lattice. Such a polygon is tiled by elementary triangles of the lattice. Filling it with the lattice triangulation adds $3i+k-3$ edges for $i$ new interior vertices by Euler's formula, while $E(n+i)-E(n)\le3i$. Also, if the entire graph lies in a lattice, every unit pair is joined by maximality, since these segments belong to a plane triangulation.

Suppose we have a smallest counterexample to lattice containment. If a vertex has degree two, deletion leaves a maximizer in a lattice. Its two neighbours have distance $1,\sqrt3$ or $2$, since squared distances $a^2+ab+b^2$ for $a,b\in\Z$ cannot be $2$ modulo three. In a unit basis at $60\degc$, the difference vector is up to symmetry $(1,0),(1,1)$ or $(2,0)$, respectively. The possible common unit neighbours relative to the first endpoint are $(0,1),(1,-1)$ in the first case, $(1,0),(0,1)$ in the second and $(1,0)$ in the third. This restores the vertex in the same lattice. Thus the minimum degree is at least three.

Edge counts exclude orders four and five. At six the graph is cubic, so its complement is a six-cycle or two triangles. The latter gives $K_{3,3}$, the former a triangular prism. Both triangles of the prism bound faces since an interior point of a unit triangle has distance less than one to every point of it and cannot send an edge across its boundary. The matching edges divide the intervening annulus on the sphere into three quadrilaterals. One is exterior. The other two are parallelograms, forcing all three matching vectors, directed from one triangle to the other, to be the same $v$. In the exterior quadrilateral $A,B,B+v,A+v$ the remaining two vertices cannot both lie strictly inside, since their coordinates along $v$ in the basis $(B-A,v)$ differ by one.

\subsection{Three widths}
In a basis of unit vectors at $60\degc$ let $a,d,e$ be the ranges of the coordinates $\xi,\zeta,\xi+\zeta$ on a compact set. Its area in these coordinates is at most
\[
 ad-(a+d-e)^2/4\le(a+d+e)^2/12 .
\]
Indeed $|a-d|\le e\le a+d$. In the $a$ by $d$ rectangle the length density of $\xi+\zeta$ is symmetric trapezoidal, so the central strip maximizes area and cuts off two equal triangles. The second inequality follows by $4ad\le(a+d)^2$ and completing a square. Around a closed walk enclosing the set, each coordinate has variation at least twice its range. A unit step contributes to half the sum of variations
\[
 \max\{|\Delta\xi|,|\Delta\zeta|,|\Delta\xi+\Delta\zeta|\}\le 2/\sqrt3,
\]
with value one on lattice steps. Each unit equilateral triangle has coordinate area $1/2$ regardless of orientation.

Group bounded triangular faces into patches by edge adjacency. Reflection across common edges puts each patch in its own lattice. For patch $i$ write $t_i$ for its triangle count and $p_i$ for the number of edges incident with exactly one of its triangles. Its outer walk uses at most $p_i$ edges, since every edge of the patch belongs to a triangle. The width estimate gives
\begin{equation}\label{patch}
 \sqrt{6t_i}\le p_i.
\end{equation}
A bounded $k$-gon with $k\ge4$ shares at most $k-3$ edges with a given patch. Otherwise at most two edges are missing, so all vertices are in its lattice except possibly the vertex between two missing edges. The common-neighbour argument puts that vertex there too, contradicting the filling argument.

\subsection{The cost of nontriangular faces}
Write $t=\sum t_i$, $g=\sum_{k\ge4} f_k$, $F=\sum_{k\ge4}(k-3)f_k$, $B=\ceil{\phi(n)}-3$ and let $b$ be the outer length. Euler's formula, $g\le F$ and $\phi(n)>B+2$ give
\begin{equation}\label{rigEuler}
 b=B-F,\qquad t=2n-2-B-g,\qquad 6t>B^2-2B-5-6F .
\end{equation}
If $F=0$, paths in the interior of the outer polygon avoiding vertices show that all triangles belong to one patch, which finishes the proof.

Suppose $F=1$. Every corner of the unique rhombus is on the outer boundary. At an interior corner the angle would be a multiple of $60\degc$, allowing a unit diagonal. The four corners in circular order cut the outer boundary into arcs of lengths $l_i$. Each rhombus side cuts off a triangulated disk along its arc unless $l_i=1$. These disks are disjoint except for shared endpoints and meet the rest only at the two endpoints of their base edge. Each nontrivial disk has an interior vertex. Otherwise a triangulation of a polygon has two nonadjacent ears (take two leaves of its triangle dual tree), so one tip is off the base and has degree two in the graph. For a triangle take its third vertex. The six triangles around an interior vertex contain a regular unit hexagon, so the disk perimeter is at least six, by monotonicity of convex perimeter. For this monotonicity cut the outer convex hull successively by the six supporting half-planes of the hexagon, each cut replacing a boundary arc by a chord. Thus $l_i\ge5$ on each nontrivial arc. Minimum degree three requires at least two such arcs, giving $b\ge12$. By \eqref{patch},
\[
 6t\le\sum_{l_i>1}(l_i+1)^2\le (b-5)^2+36 .
\]
Indeed merging two lengths $u,v\ge5$ into $u+v-1,1$ increases this bound, and for two remaining arcs convexity gives the maximum at $5,b-7$. But \eqref{rigEuler} gives $6t>b^2-12$, a contradiction.

Let $F\ge2$. At order seven $B=6$, $b\le4$ and $t\ge3$, more area than a unit quadrilateral permits. For $B\ge7$ we have $t>0$ by \eqref{rigEuler} and $F\le B-3$. Order patches with $t_1$ largest, and let $x$ count outer edges not incident with patch one. By the contact bound and $\sum_{k\ge4} kf_k\le4F$,
\[
 p_1\le B-x,\quad \sum_i p_i\le B+3F,\quad
 p_i\le x+F\ (i>1),\quad \sum_{i>1}p_i\le x+4F .
\]
Apply the widths of the first lattice to the entire outer boundary, noting $2/\sqrt3-1<0.155$. Next sum $6t_i\le\sqrt{6t_1}\,p_i$, and finally treat the leading patch separately. We get
\begin{align}
 6t&\le(b+0.155x)^2,\label{w1}\\
 6t&\le(B-x)(B+3F),\label{w2}\\
 6t&\le(B-x)^2+(x+F)(x+4F).\label{w3}
\end{align}
The polygonal area bound and the positive area left over give
\begin{equation}\label{round}
 b^2-3.2>0.905\cdot6t .
\end{equation}
Indeed $\cot z\le1/z-z/3$ for $0<z\le\pi/3$ by differentiating $(1-z^2/3)\sin z-z\cos z$, and $\pi^2/3>3.2$, $\pi\sqrt3/6>0.905$. For $b=6$ the regular hexagon gives strictly $6t<36$.

\subsection{Closing the rounding gap}
For $B\ge64$, \eqref{rigEuler} and \eqref{round} imply
\[
 (B-F)^2>0.9(B^2-2B-5-6F).
\]
The difference decreases for $F\le B-3$ and is negative at $F=0.08B$. Hence $6t>B^2-2.48B-5>(B-1.4)^2$. By \eqref{w1} and \eqref{w2},
\[
 (F-1.4)/0.155<x<3F+2.48+5/B .
\]
Integrality yields $x\le3F+2$, so $F\le3$ and $4\le x\le11$. Equation \eqref{w3} now gives
\[
 6t\le(B-4)^2+14\cdot23<B^2-2B-23<6t,
\]
using \eqref{rigEuler}.

For completeness the entire remaining integer calculation follows. $N$ is the least possible order for a given $B$ and $T\le6t$. All loop endpoints are inclusive.
\begin{small}
\begin{verbatim}
for B in 7..63:
    N = floor(((B+2)^2 + 3)/12) + 1
    for F in 2..B-3:
        b = B-F
        T = 6*(2*N-2-B-F)
        if 1000*b^2-3200 <= 905*T: continue
        for x in 0..b:
            if (1000*b+155*x)^2 < 1000000*T: continue
            if (B-x)*(B+3*F) < T: continue
            if (B-x)^2+(x+F)*(x+4*F) >= T: record(B,F,x)
\end{verbatim}
\end{small}
Here are the counts of pairs, pairs passing \eqref{round}, triples tried, triples passing through \eqref{w2}, and triples recorded, respectively.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$B$ & pairs & left & triples & through \eqref{w2} & recorded\\
\midrule
7--15 &63&1&7&6&6\\
16--31 &312&13&311&22&0\\
32--47 &568&26&1021&32&0\\
48--63 &824&36&1962&29&0\\
\bottomrule
\end{tabular}
\end{center}
The recorded triples have $B=8,F=2,0\le x\le5$. Here $b=6,T=36$, excluded by the strict hexagon bound. This proves Theorem~\ref{rigid}.

\section{Questions}
The moving pairs of Section~\ref{construction} use two opportunities per turn to cross a background direction. A sharper upper bound would have to control how often a background direction can be used by different turns at once. In a disk, Lemma~\ref{block} locates a related obstruction in faces that cannot be swept in a narrow direction interval. Deciding whether these can improve on the row construction would settle the leading coefficient at fixed radius. For unrestricted maximizers, the contact estimate shows why rounding the edge bound does not release a second lattice. A quantitative version would bound the number of vertices outside the largest lattice patch when a prescribed number of edges is lost.

\end{document}